\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.8in,centering]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\aT}{\mathrm{aT}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\Fil}{\operatorname{Fil}}

\newcommand{\codim}{\operatorname{codim}}

\newcommand{\EE}{\mathbb E}

\title[The Mumford--Tate and Ogus conjectures]{The Mumford--Tate conjecture implies the Ogus conjecture over number fields}
\author{Sihan Chen}

\hypersetup{
  pdfauthor={Sihan Chen},
  pdftitle={The Mumford--Tate conjecture implies the Ogus conjecture over number fields},
  pdfsubject={Absolute Tate tensors and crystalline Frobenius},
  bookmarksnumbered=true
}
\date{}
\newcommand{\alg}{\overline{\mathbb Q}}
\newcommand{\Og}{\mathrm{Og}}
\newcommand{\dRB}{\mathrm{dRB}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\gr}{\operatorname{gr}^W}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\one}{\mathbf 1}
\newcommand{\wt}{\mathbb G_m}
\begin{document}
\begin{abstract}
We prove that the Mumford--Tate conjecture implies Ogus's absolute Tate
conjecture for every abelian variety over a number field. The main
unconditional theorem identifies the commutant of the connected
absolute Tate group on first cohomology with the geometric endomorphism
algebra after scalar extension. In particular, Ogus's conjecture holds
for every abelian surface and every geometrically simple abelian variety
of prime dimension. The implication extends to Andr\'e motives of abelian
type. It yields the absolute Tate comparison in all degrees on products
of K3 surfaces, projective hyper-K\"ahler varieties of the four known
deformation types and smooth cubic fourfolds, as well as on their tensor
constructions. For Deligne one-motives we identify the unipotent radicals
of the filtered Ogus and de Rham--Betti groups with the Mumford--Tate
unipotent radical, allowing arbitrary algebraic Betti coefficient
fields in the de Rham--Betti comparison. The proof of the commutant
theorem combines a one-direction arithmetic multiplicity estimate with
a maximal subfield of the endomorphism algebra of an auxiliary power.
\end{abstract}
\maketitle

\section{Introduction}

Fix an embedding $\overline{\Q}\hookrightarrow\C$. Let $A$ be an abelian
variety over a number field $K\subset\overline{\Q}$. An \emph{absolute Tate
tensor} is a de Rham tensor defined over a finite extension $L/K$ and
fixed by the semilinear absolute crystalline Frobenius at almost all
finite places of $L$. Tensor constructions may use duals, direct sums
and Tate twists. A polarization realizes the Tate object in a tensor
construction on $H^1(A)$. For an unramified place $v\mid p$, write
$f_v=[L_v:\Q_p]$. The absolute operator $\varphi_v$ is semilinear for the
lift of the $p$-power automorphism of the residue field, and
$\varphi_v^{f_v}$ is the linear relative Frobenius. The absolute tensor
condition is independent of the finite field of definition
\cite[\S4]{Ogus}. Deligne, Ogus and Blasius proved that rational Hodge
tensors give absolute Tate tensors under de Rham--Betti comparison
\cite{DeligneHodge,Ogus,Blasius}. See also
\cite[Theorem~2.1.6]{Tang}. Ogus's conjecture is the reverse inclusion
\cite[Hope~4.11.3]{Ogus}.

\subsection{Abelian varieties}
We use Tang's definition of the absolute Tate group $G_{\aT}(A)$
via Weil restriction \cite[Definition~2.2.4]{Tang}, compared with the
Betti representation of $G_{\MT}(A)=\MT(H^1_{\mathrm B}(A,\Q))$.

\begin{theorem}\label{thm:main}
Let $A$ be an abelian variety over a number field. Suppose that, for some
prime $\ell$, the connected algebraic monodromy group of $A$ on
$H^1_{\mathrm{\acute et}}(A_{\overline K},\Q_\ell)$ is the base change of
its Mumford--Tate group. Then, under de Rham--Betti comparison, the
absolute Tate tensors and the rational Hodge tensors of $A$ coincide.
This holds in all tensor constructions and all cohomological degrees on
all powers of $A$.
\end{theorem}

The main input is the following unconditional theorem. Write
$H_{\dR}=H^1_{\dR}(A/\overline K)$ and use $\End^0=\End\otimes_{\Z}\Q$.

\begin{theorem}\label{thm:centralizer}
Let $A$ be an abelian variety over a number field. After comparison and
extension to an algebraically closed coefficient field, each irreducible
constituent of $H^1(A)$ for $G_{\MT}(A)$ remains irreducible on
$G_{\aT}(A)^\circ$. Inequivalent constituents restrict to inequivalent
representations. In particular, pullback on $H^1$ induces an isomorphism
\[
 \End^0(A_{\overline K})^{\mathrm{op}}\otimes_{\Q}\overline K
   \xrightarrow{\sim}\End_{G_{\aT}(A)^\circ}(H_{\dR}).
\]
\end{theorem}

\begin{corollary}\label{cor:main}
Ogus's conjecture holds over arbitrary number fields in each of the
following cases.
\begin{enumerate}
\item The abelian variety is geometrically simple and has prime dimension.
\item The abelian variety has dimension at most two.
\item For some $\ell$ its connected algebraic monodromy group on $H^1$
is the full symplectic similitude group.
\end{enumerate}
\end{corollary}

The prime-dimensional case follows from the Mumford--Tate theorem of
Tankeev and Ribet \cite[Theorem~2.18]{Lombardo}. A geometrically nonsimple
abelian surface becomes isogenous to a product of elliptic curves after
a finite extension, where the known results for products of elliptic
curves apply \cite[Theorem~1 and \S6.4]{Kahn}. When the connected
monodromy group is the full symplectic similitude group, the polarization
and the inclusion of connected monodromy in the Mumford--Tate group
give the required equality.

Tang proved the implication of Theorem~\ref{thm:main} over $\Q$ with
connected $\ell$-adic monodromy and treated additional cases over
number fields \cite[Theorems~1.1 and~4.2.9]{Tang}. These include
geometrically simple abelian varieties of prime dimension with
nontrivial geometric endomorphisms. Over a general number field the
semilinear Frobenius may permute the irreducible summands of the connected
absolute Tate representation. Our proof studies these permutations on an
auxiliary power of a simple isogeny factor. Assuming reducibility, we
select half of the eigensummands on this power so that the restricted
power of a distinguished tangent direction lies in the selected space
at a set of places of arithmetic density greater than one half. A
weighted multiplicity argument supplies a contradiction. The separate
degrees on the abelian base and the vector fibers also appear in
\cite{Half}. The estimate here singles out one direction in the
selected tangent space.

Bost's algebraicity theorem treats restricted Lie subalgebras at
almost all primes \cite{Bost}. Gasbarri and Herblot developed
quantitative estimates for formal germs and foliations
\cite{Gasbarri,Herblot}. Tang applied this approach to endomorphisms
fixed by Frobenius at a set of sufficiently high arithmetic density
\cite[\S5]{Tang}. The criterion below controls the restricted power
of one direction in a larger tangent space.

\subsection{Abelian motives and one-motives}
Theorem~\ref{thm:motives} extends the implication to Andr\'e motives
of abelian type. Its proof reduces to the adjoint and abelian quotients
of the Mumford--Tate group, then uses symmetric tensors to pass through
the finite central kernel. Theorem~\ref{thm:k3} gives the comparison
in all degrees on mixed products of K3 surfaces, projective
hyper-K\"ahler varieties of the four known deformation types and
smooth cubic fourfolds. For K3 surfaces this extends the divisor
comparison of Chiarellotto, Lazda and Mazzari
\cite[Theorem~6.1]{CLM}.

For a Deligne one-motive we identify the unipotent radicals of
the filtered Ogus and de Rham--Betti groups with that of its
Mumford--Tate group. The full comparison therefore reduces to the
associated graded, and in the Ogus realization it holds whenever the
abelian part satisfies the Mumford--Tate conjecture. The de Rham--Betti
theorem allows any Betti coefficient subfield of $\overline{\Q}$.
Its proof combines the analytic subgroup theorem for one-motives with
a calculation in their three weights. See Theorems~\ref{thm:mixed}
and~\ref{thm:mixed-all-coefficients}.

\subsection{Organization}
Sections~\ref{sec:extensions} and~\ref{sec:criterion} establish the
multiplicity and arithmetic estimates on vector extensions.
Sections~\ref{sec:frobenius} and~\ref{sec:auxiliary} apply them to
the absolute Tate group. Section~\ref{sec:motivic} gives the pure
motivic consequences. Sections~\ref{sec:mixed}--\ref{sec:mixed-coro}
treat one-motives.

\section{Sections of vector extensions}
\label{sec:extensions}

\subsection{Compactification and degrees}
Let $B$ be an abelian variety of dimension $b$ over a number field. Let $G$ be an extension of $B$ by a $k$-dimensional vector group $V$ obtained by quotienting its universal vector extension $\EE(B)$ by a vector subspace of the kernel. The universal vector extension is anti-affine \cite[Proposition 2.3]{Brion}, so every regular function on $G_{\overline\Q}$ is constant. A connected algebraic subgroup $J$ of $G_{\overline\Q}$ surjecting onto $B$ must be $G_{\overline\Q}$. Indeed $J/(J\cap V)$ would split the extension of $B$ by $V/(J\cap V)$, which would yield a nonconstant function after pullback if this vector group were nonzero.

The $V$-torsor $\pi:G\to B$ has the equivariant compactification $X=\mathbf P_B(\cU)$ of lines in the vector bundle associated to the translation action on $V\oplus\Q$. Thus $\cU$ is an extension of $\cO_B$ by $V\otimes\cO_B$. Fix a sufficiently high power $P$ of an ample line bundle on $B$ so that $P$ is very ample and normally generated. Use the line bundles
\[
 \cL_{D,E}=\cO_X(D)\otimes\pi^*P^E,\qquad D,E\ge1.
\]

\begin{lemma}\label{lem:degree}
The complete linear system of $\cL_{D,E}$ gives a projectively normal embedding, with
\begin{align}
 R_{D,E}:=h^0(X,\cL_{D,E})&=\binom{D+k}{k}h^0(B,P^E)\asymp D^kE^b,\label{eq:rk}\\
 \deg_{\cL_{D,E}}X&=\binom{b+k}{k}D^k E^b\deg_P B.\label{eq:vol}
\end{align}
If a connected algebraic subgroup $J$ has abelian image $B'$ and $\dim(J\cap V)=w$, then
\[
 \deg_{\cL_{D,E}}\overline J=\binom{\dim B'+w}{w}D^w E^{\dim B'}\deg_P B'.
\]
For every $y\in G$, the bundle $\cL_{D,E}^2\otimes
t_y^*\cL_{D,E}^{-1}$ is globally generated. For the action
$\mu:G\times X\to X$ and an affine open $U\subset G$, the bundle
$\operatorname{pr}_X^*\cL_{D,E}^2\otimes\mu^*\cL_{D,E}^{-1}$ is
globally generated over $U\times X$.
\end{lemma}

\begin{proof}
Each representation of $V$ occurring in $\operatorname{Sym}^D\cU^\vee$, in the tensor products below, or in the kernels of their multiplication maps has a filtration with trivial successive quotients. The associated bundles have corresponding filtrations by trivial bundles. Tensoring by $P^E$ kills higher cohomology for $E\ge1$. The projective bundle formula gives \eqref{eq:rk} and \eqref{eq:vol}, since $c_i(\cU)=0$ for $i>0$. The reduction of the structure group of $G|_{B'}$ to $J\cap V$ given by $J$ identifies $\overline J$ with the projectivization of its associated rank-$w+1$ subbundle in $\cU|_{B'}$. The same computation gives the degree formula.

For any subscheme $Z\subset B$ of length at most two, $H^1(B,I_ZP^E)=0$ by very ampleness and the vanishing for $P^E$. The filtration gives the same vanishing after tensoring with $\operatorname{Sym}^D\cU^\vee$. This separates length-two subschemes of $X$ projecting onto a length-two subscheme of $B$, by relative generation of $\cO_X(D)$. Those in one fiber are separated by $\cO(D)$ on the fiber, since the restrictions of global sections to that fiber are surjective. For normal generation, filter the multiplication of sections of $\operatorname{Sym}^D\cU^\vee\otimes P^E$ and $\operatorname{Sym}^{aD}\cU^\vee\otimes P^{aE}$, $a\ge1$, first into sections of their tensor product. The multiplication on each associated quotient is surjective by normal generation of $P$. The filtrations on sections are exact by the higher cohomology vanishing. The fiber multiplication to $\operatorname{Sym}^{(a+1)D}\cU^\vee\otimes P^{(a+1)E}$ also stays surjective on sections since its kernel has the same vanishing. Smoothness of $X$ then gives projective normality.

For $y\in G$, set $a=\pi(y)$. The bundle $\cO_X(1)$ is
$G$-linearized, and the theorem of the square gives
\[
 \cL_{D,E}^2\otimes t_y^*\cL_{D,E}^{-1}
 \simeq \cO_X(D)\otimes\pi^*(t_{-a}^*P)^E .
\]
The symmetric power filtration, tensored by the translated ample
bundle, gives vanishing of higher cohomology and global generation
on each fiber over $G$ of the indicated bundle on $G\times X$.
Cohomology and base change give relative generation. An affine
base then gives global generation.
\end{proof}

\subsection{Integral sections and their norms}
\begin{lemma}\label{lem:arith}
Fix projective flat models of $X$ and the two line bundles, enlarging a model as necessary, and smooth Hermitian metrics at infinity. The space of sections of $\cL_{D,E}$ has a basis over its ground field whose members are integral on the models and of sup norm at most
\[
 \exp\!\big(C(D+E+1)\log(D+E+2)\big)
\]
at every infinite place. The constant is independent of the two positive integers.
\end{lemma}

\begin{proof}
Write $t$ for the invariant section of $\cO_X(1)$ cutting out the boundary. Take a basis $\lambda_1,\ldots,\lambda_k$ of $V^\vee$. Pushing the torsor out along $\lambda_j$ gives a $\mathbf G_a$-torsor of class $\alpha_j\in H^1(B,\cO_B)$. The torsor of first-order differential operators on $P$ with given invariant symbol $v\in\Lie B$ has class the contraction of $c_1(P)$ with $v$, up to the sign convention. This follows by differentiating the transition functions of $P$. The resulting map $\Lie B\to H^1(B,\cO_B)$ is the differential of the polarization, up to sign, and is an isomorphism. Choose $v_j$ and an isomorphism of the two additive torsors. Choose an invariant vector field $X_j$ on $G$ lifting $v_j$.

In a local frame $e_i$ of $P$, the pushout torsor gives an
affine-linear function $u_{j,i}$ on the vector fibers with linear
part $\lambda_j$. Use signs so that on an overlap
$e_{i'}=g_{ii'}e_i$ the coordinate satisfies
\[
 u_{j,i'}=u_{j,i}+v_j(g_{ii'})/g_{ii'} .
\]
This is the cocycle of the torsor of lifts of $v_j$ to first-order
differential operators on $P$. For a local section written
$f_i e_i^E$, the expression $(X_j f_i+E u_{j,i} f_i)e_i^E$
is independent of the frame by the product rule.
The invariant vector field $X_j$ commutes with vector translations,
so it preserves fiber degree in each affine torsor chart. It
extends to $X$, and the linearization on $\cO_X(1)$ lifts it
to an operator killing the invariant section $t$.
Multiplication by $t$ clears the simple boundary pole of each
$u_{j,i}$. The tensor product rule thus yields global first-order
operators
\[
 \nabla_{j,D,E}:\cL_{D,E}\longrightarrow\cL_{D+1,E},
\]
whose expressions on $G$ in the fiber frame $t^D$ are $X_j+Eu_j$. Multiply all these operators by one fixed integer to extend them to the integral models. To see the uniformity, clear denominators on the two fixed line bundles, their first principal parts, and the maps of symbols used in the tensor rule. The tensor rule for integral maps of a common symbol produces all $D,E$ with no further denominator. Also scale $t$ and a spanning basis of $H^0(B,P)$ to be integral.

By normal generation one can choose a basis of $H^0(B,P^E)$ among products of $E$ fixed sections, of sup norm $\le C^E$. For every such basis element and every multiindex $\nu$ with $|\nu|\le D$, apply $|\nu|$ of the integral operators in a fixed order with multiplicities $\nu_j$, starting with fiber degree zero. Multiply by $t^{D-|\nu|}$ afterwards. The highest fiber term of the result has degree $|\nu|$ and is a nonzero constant multiple of $E^{|\nu|}\lambda^\nu$ times the chosen starting section. Comparing successive fiber degrees proves independence, and \eqref{eq:rk} proves that these sections form a basis.

For the norm estimate take finitely many bundle charts with strictly smaller polydiscs covering $X(\C)$. The derivative coefficients of one operator in the fixed local frames are bounded independently of $D,E$, and its multiplication coefficient is $O(D+E+1)$ by the tensor rule for two fixed lifts. Along a composition use nested polydiscs with radii decreasing in steps of size comparable to $1/(D+1)$. Cauchy's inequality gives a factor at most $C(D+E+1)$ per step. Changing frames, comparing the fixed metrics, and multiplying by powers of $t$ cost a further $C^{D+E+1}$ overall. There are finitely many complex embeddings. This proves the assertion.
\end{proof}

\subsection{Growth of the exponential pullback}
\begin{lemma}\label{lem:growth}
Let $W\subset\Lie G$ be defined over the ground field and give it a fixed basis. At every complex embedding the pullback of $\cL_{D,E}$ to $W_\C$ by the exponential has an entire nonvanishing frame such that the negative logarithm of its norm at $z$ is bounded above by
\[
 C E(1+\|z\|^2)+C D\log(2+\|z\|).
\]
Its value at zero compares with the tensor power of any two fixed algebraic frames there with logarithmic cost $O(D+E)$.
\end{lemma}
\begin{proof}
Split $\Lie G_\C$ linearly over $\Lie B_\C$. The period lattice of $G(\C)$ is the graph of an additive map $a:\Lambda_B\to V(\C)$, because the vector kernel is contractible. In the trivialization upstairs the lattice action on the rank-$k+1$ bundle translates $(u,t_0)$ to $(u+t_0 a(\lambda),t_0)$. The vector component of the exponential lift is linear in $z$. The section $(u(z),1)$ frames the tautological line. Its norm is at most $C(1+\|z\|)$, because translating the base to a bounded fundamental domain uses a period $\lambda=O(1+\|z\|)$ and $a(\lambda)=O(\|\lambda\|)$. It is also bounded below by a positive constant from its last coordinate in the fundamental domain. An invariant-curvature metric on $P$ gives an entire frame on $\Lie B_\C$ whose log norm is a Hermitian quadratic form up to a constant, by the usual analytic description of a line bundle on a complex torus. Fixed smooth metrics differ by bounded factors on the compact base. Dualizing the tautological frame and taking the indicated tensor powers proves both claims.
\end{proof}

\section{A criterion using one direction of restricted powers}
\label{sec:criterion}

\subsection{The weighted zero estimate}
Assume in this section that $W\subset\Lie G$ has dimension $d=k\ge1$ and its basis is $z_1,\ldots,z_d$. Write $N=D E^{b/d}$. The letter $z_j$ also denotes the associated invariant derivation, and we use the dual coordinates for Taylor coefficients. The following two geometric hypotheses will be proved for our application.
\begin{align}
 &\exp(\C z_1)\ \text{is Zariski dense in }G_\C,\label{eq:anchor}\\
 &\frac{\deg_{\cL_{D,E}}X}{\deg_{\cL_{D,E}}\overline J}
       \le C N^{c_J},\qquad
       c_J=\codim_W(W\cap\Lie J),\label{eq:subhyp}
\end{align}
where \eqref{eq:subhyp} holds uniformly in $D,E$ and all proper connected algebraic subgroups over an algebraic closure. By \eqref{eq:anchor} every $c_J$ is positive. For an integer $B_0\ge1$, give $z_1$ weight $1$ and the remaining directions weight $B_0$. The weighted order of a nonzero section on the formal exponential is the minimum $\alpha_1+B_0\sum_{j>1}\alpha_j$ of a nonzero Taylor coefficient in any frame nonvanishing at the origin.

\begin{lemma}\label{lem:weighted}
Under \eqref{eq:anchor}--\eqref{eq:subhyp} there is a constant $C_0$
independent of $B_0,D,E$ such that, for each fixed $B_0$ and all
sufficiently large $D,E$, every nonzero section of $\cL_{D,E}$ over
the algebraic closure of the ground field has weighted order at most
$C_0B_0^{1-1/d}N$.
\end{lemma}

\begin{proof}
Put $n=\dim G$ and $L_X=\cL_{D,E}$. Write $\partial_j$ for the invariant
derivation in direction $z_j$. They commute. For an integer $T\ge1$ use
the derivatives $\partial^\alpha$ with
\[
 \alpha\in\mathcal P_T
 =\{\alpha\in\N^d:\alpha_1+B_0\textstyle\sum_{j>1}\alpha_j\le T\}.
\]
This set is closed under taking componentwise smaller indices, and the
sum of two indices in $\mathcal P_T$ and $\mathcal P_{T'}$ is in
$\mathcal P_{T+T'}$. For an ideal on $G$, the derivatives in
$\mathcal P_T$ of any local generating set generate the same differential
ideal. This follows from the product rule and the closure under smaller
indices. For a section, use its local functions in local frames.

We first record the degree cost of this operation in the $L_X$
embedding. Given $s\in H^0(X,L_X^m)$, consider
\[
 r^m\,\mu^*s\in H^0(U\times X,\operatorname{pr}_X^*L_X^{2m}),
 \qquad
 r\in H^0(U\times X,\operatorname{pr}_X^*L_X^2\otimes\mu^*L_X^{-1}),
\]
where $\mu$ is translation and $U$ is an affine neighborhood of the
identity. Evaluate its divided derivatives in the $U$ variable at the
identity. The resulting coefficients are global sections of $L_X^{2m}$.
Near any point of $X$, choose $r$ nonvanishing at that point over the
identity using Lemma~\ref{lem:degree}. In local frames it multiplies the
Taylor series of $s$ along translation by a unit. The product rule for
the derivatives in $\mathcal P_T$, applied also to the inverse unit,
shows that these global sections give precisely the required local
ideal. In particular the degree cost is a factor of two, independent
of $T$ and $B_0$. Projective normality makes these sections homogeneous
equations of degree $2m$ in the embedding. A fixed translation has the
same degree cost, using global generation of
$L_X^2\otimes t_y^*L_X^{-1}$ for any $y\in G$.

Suppose the weighted order of a nonzero $s\in H^0(X,L_X)$ at the
identity exceeds $nT$. On $G$ form the ideals $\mathcal I_0,\ldots,
\mathcal I_n$ by starting with the ideal of $s$ and applying the
differential-ideal operation at each step. In a local frame at the
identity the generators at the $i$th step are combinations of
derivatives with indices in $\mathcal P_{iT}$. Thus every zero locus
contains the identity, and the chain starts in dimension at most
$n-1$. The maximal dimension of a component containing the identity
must agree at two consecutive steps. A component $Y$ through the
identity of that dimension at the later step is also a component at
the earlier step. Let $\mathcal I$ be the earlier ideal. In particular
the $\mathcal P_T$ derivatives of $\mathcal I$ vanish on $Y$.

Let $\mathcal J$ be the sum of the translated ideals $t_y^*\mathcal I$
for $y\in Y$. Its zero set consists of $x$ with $x+Y\subset V(\mathcal
I)$. Near the identity this set equals the translation stabilizer of
$Y$. Indeed, $x+Y$ is irreducible and must lie in one of the finitely
many components of $V(\mathcal I)$. For each component other than $Y$,
the condition that it contain $x+Y$ is closed and fails at the
identity. Inclusion $x+Y\subseteq Y$ then gives equality by dimension.
Consequently the connected stabilizer $J$ is an irreducible component
of $V(\mathcal J)$ on $G$. It is proper since $Y$ lies in the divisor
of $s$. The $\mathcal P_T$ derivatives of $\mathcal J$ vanish along
$J$, since invariant derivations commute with translation, and
$J+Y=Y$.

The preceding degree bounds give equations for $\mathcal J$ of degree
at most $2^{n+1}$ on $X$ near the generic point of $\overline J$.
Each translation contributes sections in such degrees, and their
span in the corresponding finite-dimensional spaces suffices. Multiply
by monomials in the projective coordinates to put the equations in a
common degree. This leaves the local ideal intact because some
projective coordinate is invertible at each point.
Nakamaye's refined B\'ezout bound
\cite[Theorem~1.1 and inequality~(1.4.1)]{Nak} gives
\[
 \operatorname{length}
  \bigl(\mathcal O_{X,\eta_J}/\mathcal J\mathcal O_{X,\eta_J}\bigr)
  \deg_{L_X}\overline J
 \ \ll_n\ \deg_{L_X}X ,
\]
where $\eta_J$ is the generic point of $\overline J$. This is the
component and stabilizer argument of \cite[\S4]{Nak}. In this application
there is only one sample point, so a component through the identity
suffices.

We give the local length bound, keeping the dependence on $B_0$.
Let $R=\mathcal O_{X,\eta_J}$ with maximal ideal $\mathfrak m$ and
residue field $k(J)$. Put $c=c_J$. Since $\exp(\C z_1)$ is Zariski
dense, $z_1$ has nonzero normal class along $J$. Choose $c$ directions
among the $z_i$, including $z_1$, that are independent in the normal
space at $\eta_J$. Choose $c$ elements $t_1,\ldots,t_c\in\mathfrak m$
dual to these directions at $\eta_J$. For each chosen multiindex
$\alpha\in\mathcal P_T$ supported on the $c$ directions, let
$j=|\alpha|$. The divided derivative of order $\alpha$, followed by
reduction to $k(J)$, gives a $k(J)$-linear functional on
$\mathfrak m^j/\mathfrak m^{j+1}$. It vanishes on the image of
$\mathcal J R\cap\mathfrak m^j$. Localization preserves this
vanishing by the product rule and the closure of $\mathcal P_T$ under
smaller indices. For fixed $j$ the functionals are independent because
on the degree-$j$ monomials in the $t_i$ they extract the corresponding
coefficients. Summing over $j$ gives a lower bound for the length by
the number of these indices. This is the weighted form of the local
length estimate in \cite[Theorem~2.9 and Remark~2.11]{Nak}.

When $T\ge 2dB_0$ one may take the first index up to
$\lfloor T/(2c)\rfloor$ and the other $c-1$ indices up to
$\lfloor T/(2cB_0)\rfloor$. The number of such indices is
$\gg_d T^c/B_0^{c-1}$. Together with \eqref{eq:subhyp} this gives
\[
 T^c/B_0^{c-1}\ll N^c,
 \qquad
 T\ll B_0^{1-1/c}N\le B_0^{1-1/d}N.
\]
Take the largest integer $T$ with $nT$ below the weighted order.
The case $T<2dB_0$ satisfies the claimed bound for every fixed $B_0$
once $N$ is sufficiently large. The leading constant is independent
of $B_0,D,E$.
\end{proof}

\subsection{The arithmetic density bound}
We will use the following normalization. For an unramified place
$v\mid p$ of the ground field $L$ put
\[
 w(v)=\frac{[L_v:\Q_p]}{[L:\Q]}\frac{\log p}{p-1},
 \qquad
 M(x)=\sum_{p\le x}\frac{\log p}{p-1}\sim\log x .
\]
The upper arithmetic density of $S$ is the limit superior of
$M(x)^{-1}\sum_{v\in S,\ p\le x}w(v)$. A finite set of omitted
places does not affect the density. At every unramified rational
prime the sum of the local degree factors over all $v\mid p$ is one.

\begin{proposition}\label{prop:direction}
Suppose that \eqref{eq:anchor}--\eqref{eq:subhyp} hold with $b>0$
and $\dim W=\dim V=d>0$. Outside a fixed finite set, take reductions
in a smooth group model. The places $v$ where the restricted
$p$th power of $z_1\bmod v$ belongs to $W\bmod v$ have upper
arithmetic density at most $1/2$.
\end{proposition}

\begin{proof}
Assume the opposite. Choose $a>0$ and cutoffs $x\to\infty$ along which the arithmetic prime weight for the places failing the condition on $z_1$, divided by $\log x$, is at most $1/2-a$. This is possible since $M(x)/\log x\to1$. Constants below may depend on the fixed varieties and bases. A subscript $B_0$ allows dependence on the weight parameter.

\textit{The coefficient estimate at finite places.}
Order the monomials by weighted order, breaking ties by a fixed
monomial order. At a good unramified place with $p>B_0$ for which
$z_1^{[p]}$ is in $W$ modulo $v$, choose an integral constant
combination $z'$ of the $z_j$ lifting $z_1^{[p]}$. On the integral
local ring the invariant differential operator
\[
 Q_1=(z_1^p-z')/p
\]
preserves integrality because reduction of $z_1^p$ on functions is the derivation $z_1^{[p]}$. This statement holds on the whole smooth group chart since invariant derivations are determined by their value at the identity. The operators $Q_1,z',z_j$ commute, as each is a polynomial with constant coefficients in commuting invariant derivations. If the earlier coefficients vanish, replace every block $z_1^p$ in $z^\alpha$ by $pQ_1$. On expanding back over the fraction field, each error term containing at least one $z'$ in place of $z_1^p$ is a sum of $W$-derivatives of strictly smaller weighted order, since $\mathrm{wt}(z')\le B_0<p$. At the identity each error is zero. For an integral section in a local integral frame, the numerator of the $\alpha$ coefficient is thus divisible by $p^{\lfloor\alpha_1/p\rfloor}$. Writing $i=|\alpha|$ and $j=\sum_{h>1}\alpha_h$, the denominator of its divided derivative is bounded in $p$-valuation by
\[
       \frac{\alpha_1}{p(p-1)}+\frac{j}{p-1}.
\]
At other good-model places the trivial factorial bound is $i/(p-1)$, and the coefficient is integral whenever $p>i$. The trivial bound is sufficient for every direction except $z_1$.

\textit{The determinant.}
Use the integral basis in Lemma~\ref{lem:arith}. In a fixed algebraic
frame, the Taylor coefficients in the chosen order define a decreasing
filtration of $H^0(X,\cL_{D,E})$ by kernels. Its successive strict drops
each have codimension one, and its intersection is zero by density.
The coefficient rows at the strict drops give an $R\times R$ matrix,
where $R=R_{D,E}$. Let $\Delta$ be its nonzero determinant. Every such
row is indexed by a multiindex of weight at most the bound in
Lemma~\ref{lem:weighted}: otherwise all previous rows of bounded
weight would already cut out the zero subspace.

At a finite place, intersect the filtration with the lattice spanned
by the integral basis. The sublattices are saturated because the
filtration is by linear subspaces. An adapted lattice basis therefore
differs by a change of basis of unit determinant. At an infinite
place take an adapted orthonormal basis for the Euclidean norm on
the coordinates of the original basis. Its sections have sup norms at
most $\sqrt R$ times the original bound. In each adapted basis the
matrix is triangular, and each diagonal entry is evaluated on a
section with its earlier coefficients zero. A change of frame affects
such a coefficient only by the frame ratio at the identity, since
every componentwise smaller index occurs earlier.

At the finitely many excluded places choose a fixed exponential
polydisc in an integral trivializing neighborhood. Cauchy's bound
and comparison at the identity of the algebraic frame with the
integral frame give a total cost $O_{B_0}(D+E+i+1)$ for an index of
total degree $i$. The frames are built from fixed frames of the two
line bundles, so this estimate is uniform in $D,E$.

\textit{The archimedean bound and the product formula.}
At infinity use the frame of Lemma~\ref{lem:growth}. Cauchy's estimate
on a polydisc of radius comparable to $(i/E)^{1/2}$ when $i\ge E$ gives
the following upper bound for the logarithm of an adapted diagonal
coefficient:
\[
\begin{aligned}
 &-\tfrac i2\log(i/E)+O\bigl(i+D\log(i+2)\bigr)\\
 &\hspace{1cm}+O\bigl((D+E+1)\log(D+E+2)+\log(R+1)\bigr).
\end{aligned}
 \label{eq:cauchy}
\]
For $i<E$ a fixed radius gives the same upper bound upon adding $O(E)$, with $0\log 0=0$. Use the usual normalized weights on absolute values so that their sum on a scalar satisfies the product formula and the archimedean weights sum to one. If $i\le x$, the finite-place estimates above add at most
\[
  (\tfrac12-a)\alpha_1\log x+j M(x)
   +O_{B_0}(D+E+i+1),
\]
because $\sum_p\log p/(p(p-1))$ converges.

Now fix $B_0$ and $\eta>0$, with $\eta<1$, and put $E=\lfloor D^\eta\rfloor$, $N=D E^{b/d}$. Choose $D=\lfloor (x/C_{B_0}')^{1/(1+\eta b/d)}\rfloor$ on the given subsequence, with $C_{B_0}'$ sufficiently large for Lemma~\ref{lem:weighted} to give $i\le x$ for every pivot. Thus $\log x=\log N+O_{B_0}(1)$. In the $j$ term we may use $M(x)\le(1+o(1))\log x$, and, for example, allow a coefficient $1$ instead of $1/2+o(1)$ below. From \eqref{eq:cauchy} and $i\log(N/i)\le N/e$ we see that the total contribution per pivot to the normalized log determinant is at most
\begin{equation}\label{eq:height}
 \left[-a\alpha_1+j+
       \frac{\log E}{2\log N}(\alpha_1+j)\right]\log N
   +O_{B_0}\bigl(N+(D+E+1)\log(D+E+2)\bigr).
\end{equation}
Indeed $i=O_{B_0}(N)$ and $D\log(i+2)=O_{B_0}(D\log(D+2))$ for fixed $\eta$.

The dependence of $\alpha$ on the section can now be controlled. Lemma~\ref{lem:weighted} gives $j\le C_0 B_0^{-1/d}N$ and $\alpha_1\le C_0 B_0^{1-1/d}N$. For a number $\kappa>0$, the count of indices in this region with $\alpha_1\le \kappa B_0^{1-1/d}N$ is at most
\[
 C_1\kappa N^d + O_{B_0}(N^{d-1}).
\]
This follows by bounding each of the other coordinates by $C_0 B_0^{-1/d}N$. The leading constant $C_1$ is independent of $B_0$. Since $R\ge c_0N^d$, choose $\kappa$ independently of $B_0$ so that a positive proportion of the $R$ pivots has $\alpha_1\ge\kappa B_0^{1-1/d}N$. For $S_1=\sum_{\rm pivots}\alpha_1$ and $S'=\sum_{\rm pivots}j$ this gives
\[
 S_1\ge c_1 RB_0^{1-1/d}N,\qquad
 S'\le C_0 RB_0^{-1/d}N ,
\]
where $c_1$ is independent of $B_0$. First take $B_0$ large enough that $S'/S_1\le a/4$ for sufficiently large $D$. Next take $\eta>0$ sufficiently small that $\log E/\log N\le a/2$. The sum of \eqref{eq:height} is strictly negative for all sufficiently large members of the subsequence, since $N/D=E^{b/d}\to\infty$ and $S_1\gg_{B_0}RN$. This contradicts the product formula for the nonzero $\Delta$.
\end{proof}

\section{The Frobenius actions on a simple factor}
\label{sec:frobenius}

\subsection{Groups and Frobenius}
Write $U=G_{\aT}(A)^\circ$ for the group attached to the original
variety $A$. We keep this group and extend the coefficients of its
representation in the course of the proof. Tang proves reductivity
and the inclusion $U_{\C}\subseteq G_{\MT}(A)_{\C}$, and proves
equality of ranks under the Mumford--Tate conjecture
\cite[Corollaries~2.2.9, 2.3.6 and Lemma~3.2.2]{Tang}.

After finite extension take an isogeny decomposition into powers of
pairwise geometrically nonisogenous simple factors and define all the
geometric endomorphisms. Algebraic projectors and endomorphisms commute
with $U$. For a simple factor $A_0$, let $U_0$ be the image of $U$ on
$H=H^1_{\dR}(A_0)$ after scalar extension and use its diagonal action
on powers of $A_0$. The projected group is connected reductive.

We use two consequences of Tang's construction. The first is
semilinear normalization of $U$ by $\varphi_v$ at almost all
unramified places of a field of definition of the data
\cite[\S4.1.4]{Tang}. It also holds for $U_0$, since the algebraic
factor projectors commute with these operators.

For the second, take a normal extension $L/\Q$ containing the
fields of definition of the data, the field of connected
$\ell$-adic monodromy for $A$ and the coefficient field of a finite
family of absolute Tate tensors defining
$G_{\aT}(\operatorname{Res}_{K/\Q}A)$. At degree-one places of $L$,
absolute Frobenius is linear. At almost all such places it fixes the
defining family on the Weil restriction, so its projection belongs
to $G_{\aT}(A)$ by \cite[Remark~2.2.5 and Lemma~2.2.6]{Tang}.
At a set of prime ideals of natural density one over $L$, the
Zariski closure generated by the relative Frobenius on $H^1(A)$
is a connected torus \cite[Theorem~3.1.5]{Tang}. The theorem on tori
transfers from the $\ell$-adic action to the crystalline action by
comparison of characteristic polynomials \cite{KatzMessing}.
Both operators are semisimple, and the character relations among
their eigenvalues describe the closure of the cyclic subgroup.
At a degree-one place in this set, the absolute Frobenius therefore
belongs to $U$.
If a rational prime splitting completely in $L$ has an exceptional
prime above it, the exceptional prime has norm equal to that
rational prime. The exceptional rational primes in the split layer
have density zero, and partial summation gives zero normalized
arithmetic weight there.

\subsection{Irreducible constituents}
Let $\mathcal D$ be the rational algebra of endomorphisms acting on $H$, using the opposite algebra if necessary for the contravariant realization. It is a central division algebra over a number field $F$. Put $[F:\Q]=e$, $[\mathcal D:F]=q^2$. Over algebraic coefficients the paired decomposition for the actions of $\mathcal D$ and $G_{\MT}(A_0)$ is
\[
 H=\bigoplus_{\tau:F\hookrightarrow\overline\Q}
                      P_{\tau,0}\otimes N_\tau,\qquad
 \dim P_{\tau,0}=q,\quad \dim N_\tau=\frac{2g}{e q}.
 \label{eq:isotypic}
\]
The algebra $\mathcal D\otimes_{F,\tau}\overline\Q$ acts as the
full matrix algebra on $P_{\tau,0}$, and $N_\tau$ is irreducible
for $G_{\MT}(A_0)$. Indeed the rational Hodge endomorphisms of
$H^1(A_0)$ are the rational algebraic endomorphisms. Semisimplicity
and this commutant description give the decomposition. The
dimension formula follows by regarding the Betti realization as a
module over the division algebra. The Hodge filtration on the
$\tau$-summand has the form $P_{\tau,0}\otimes F_\tau$, since it
is preserved by $\mathcal D$.

Each $N_\tau$ restricts multiplicity-freely to $U_0$. To see this,
use the Frobenius-torus argument of \cite[\S4.1.2 and
Lemma~4.1.7]{Tang} on the whole variety $A$. Faltings's theorem
\cite{Faltings} identifies the $\ell$-adic commutant over a field
where all endomorphisms are defined. The $\ell$-adic counterpart of
$N_\tau$ is consequently absolutely irreducible. Pink's theorem
\cite[Theorem~5.10 and Table~4.2]{Pink} gives multiplicity one for the
weights of a maximal torus on this constituent. Choose a generic
Frobenius torus at a degree-one place as above with unramified
$G_{\MT}(A)$ at the residue characteristic. Kisin's comparison
\cite[Corollary~2.3.1]{Kisin}, in the form used by Tang, identifies
these weights with those on the crystalline constituent. The latter
torus lies in $U$. Any repeated $U_0$ constituent would therefore
repeat a torus weight.

The irreducible $U_0$-representations in $H$ all have the same
dimension. Group the isotypic components by dimension. Their
projectors are fixed under semilinear conjugation by almost all
$\varphi_v$ because each $\varphi_v$ normalizes $U_0$. Bost's
crystalline endomorphism theorem
\cite[Theorem~2.3]{Bost}\cite[Theorem~2.3.3]{Tang} makes each
projector an algebraic rational endomorphism of $A_0$. Since $A_0$
is geometrically simple, its endomorphism algebra has no nontrivial
idempotents. This is the argument of \cite[Proposition~4.1.5]{Tang}
applied to the projected group. Write
\[
     N_\tau=\bigoplus_{j=1}^{r}N_{\tau j},\qquad
     u=\dim N_{\tau j}=\frac{2g}{eqr}.
 \label{eq:blocks}
\]
The number $r$ is independent of $\tau$ because all blocks have the
same dimension and all $N_\tau$ have the same dimension. We prove
$r=1$.

\section{A maximal subfield and an auxiliary power}
\label{sec:auxiliary}

\subsection{Eigenlines and the Frobenius permutation}
Fix a maximal subfield $E_0$ of $\mathcal D$ over $F$, so that $[E_0:F]=q$. Identify it with a subfield of $\overline\Q$. Choose a finite Galois extension $L/\Q$ containing $E_0$, its conjugates, and the data above, including all the summands of \eqref{eq:blocks}. Require $[L:\Q]$ even by making a further finite extension if needed. Keep distinct the field $E_0$ in the endomorphism algebra and the integer $E$ in the bidegree. Write $m=[L:E_0]$ and $\Gamma=\Gal(L/\Q)$. The regular representation of $L/E_0$ gives an inclusion
\[
 L\ \subset\ M_m(E_0)\ \subset\ C_0=M_m(\mathcal D).
\]
This is a maximal subfield of the central simple algebra $C_0$ over $F$, since $[L:F]=qm$. The algebra $C_0$ acts by rational algebraic endomorphisms on the realization of $A_0^m$. Enlarge the field of definition of the original endomorphisms before choosing $m$. The displayed matrices then yield endomorphisms over the same $L$, since their entries already belong to $\mathcal D$.

In the factor for $\tau$ of $H^1_{\dR}(A_0^m)$ the multiplicity space $P_\tau$ now has dimension $qm$ and $C_0\otimes_{F,\tau}L=\End_L(P_\tau)$. The field in the displayed inclusion acts with one-dimensional eigenlines
\[
 Lf_h\subset P_\tau,\qquad h\in\Gamma,\quad h|_F=\tau.
\]
Here $f_h$ denotes any nonzero generator and the line alone is canonical. This follows from the splitting of the maximal separable subfield over $L$. Thus the full eigenspace for $h$ is $Lf_h\otimes N_\tau$. If $v\mid p$ is unramified in $L$, let $g_v\in\Gamma$ be the Frobenius element for the specified place. Away from fixed exceptions every element of this field of rational endomorphisms commutes with $\varphi_v$. Consequently $\varphi_v$ carries the $h$-eigenspace to the $g_vh$-eigenspace. Its semilinear normalization of the diagonal group $U_0$ and multiplicity-freeness inside \emph{each} eigenspace give permutations of the blocks
\[
 \varphi_v(L_v f_h\otimes N_{\tau j,L_v})
       =L_v f_{g_vh}\otimes N_{g_v\tau,j',L_v}.
 \label{eq:frob}
\]
The primes where $g_v=1$ and $\varphi_v\in U_0$ fix each block individually.

The projections onto the blocks of \eqref{eq:frob} preserve the Hodge
filtration. Each such projection commutes with the projected connected
absolute Tate group acting diagonally on the auxiliary power.
It is therefore fixed by Frobenius at infinitely many degree-one
places in the split layer. Tang's filtration lemma
\cite[Lemma~2.1.3]{Tang} puts each projector in
$\Fil^0\End(H^1_{\dR}(A_0^m))$. This amounts to preservation of
$\Fil^1$ and gives
\[
 F_\tau=\bigoplus_j (F_\tau\cap N_{\tau j}).
\]
Put $a_{\tau j}=\dim(F_\tau\cap N_{\tau j})$ and
$b_{\tau j}=u-a_{\tau j}$. Since $\dim H/\Fil^1H=g$, choose
$h_0,j_0$ with $b_{\tau j_0}>0$ for $\tau=h_0|_F$. Fix a
nonzero vector in that tangent quotient.

\subsection{Selecting half the eigensummands}
Assume $r\ge2$. For every $h$ choose an integer $s_h\in\{\lfloor r/2\rfloor,\lceil r/2\rceil\}$ with $\sum_hs_h=|\Gamma|r/2$. This uses evenness of $|\Gamma|$ if $r$ is odd, and gives $1\le s_h<r$. We choose subsets $I_h\subset\{1,\ldots,r\}$ of size $s_h$. For each $g\in\Gamma$, the total normalized weight of the places $g_v=g$ tends to $1/|\Gamma|$. For a rational prime of Frobenius class $\mathcal C$ in $L$, conjugation distributes the element $g_v$ uniformly through $\mathcal C$ when the places above that prime are counted with their common local degree. The assertion follows by Chebotarev and partial summation. Take joint limits along a subsequence of $x$ for all the finitely many weights in which $g_v=g$ and \eqref{eq:frob} sends the anchor block $(h_0,j_0)$ to $(gh_0,j')$. Choose $I_{gh_0}$ as the $s_{gh_0}$ most frequent target indices in that conditional distribution. At $g=1$ the index $j_0$ has conditional mass one. It follows that the set of places for which the anchor lands among the selected blocks has upper arithmetic density at least
\[
 \frac1{|\Gamma|}\sum_{g\in\Gamma}\frac{s_{gh_0}}r
       +\frac{1-s_{h_0}/r}{|\Gamma|}
   =\frac12+\frac{1-s_{h_0}/r}{|\Gamma|}>\frac12 .
 \label{eq:advantage}
\]
In particular $j_0\in I_{h_0}$. This estimate uses the individual
target distribution for each $g$ along the chosen subsequence.

For $\tau,j$ let $T_{\tau j}\subset P_\tau$ be the span of $f_h$ with $h|_F=\tau$ and $j\in I_h$. Form the de Rham subspace
\[
       H_*=\bigoplus_{\tau,j}T_{\tau j}\otimes N_{\tau j}
              \subset H^1_{\dR}(A_0^m/L),\qquad
       \dim H_* = u\sum_hs_h=g m.
\]
Put $B=(A_0^\vee)^m$ and $F_* =H_*\cap\Fil^1H^1_{\dR}(A_0^m/L)$. The universal extension has $\Lie\EE(B)=H^1_{\dR}(A_0^m/L)$ with $\Fil^1$ the Lie algebra of its vector kernel \cite[\S5.2]{Tang}. Take $G=\EE(B)/F_*$, viewing $F_*$ as an algebraic vector subgroup. Put $W=H_*/F_*\subset\Lie G$. It projects injectively into $\Lie B$. Writing $t_{\tau j}=\dim T_{\tau j}$ gives
\[
\begin{aligned}
     b&=\dim B=g m,\\
     d&=\dim W=\sum_{\tau,j}b_{\tau j}t_{\tau j}
          =g m-\dim F_*=\dim\ker(G\to B)>0.
\end{aligned}
 \label{eq:balanced}
\]
Let $z_1\in W$ be the image of the product of $f_{h_0}$ with a
lift of the chosen tangent vector in $N_{\tau j_0}$. Complete
$z_1$ to an $L$-basis of $W$. At good unramified places the
restricted power in $\Lie\EE(B)$ is the reduction of absolute
crystalline Frobenius under the integral identification
\cite[p.~138]{Mumford}\cite[proof of Lemma~5.2.6]{Tang}.
Every algebraic group quotient respects restricted powers. At the
places in \eqref{eq:advantage}, Frobenius sends the chosen lift of
$z_1$ into $H_*$ by \eqref{eq:frob}. Hence the restricted power of
$z_1$ lies in $W$ after reduction. We omit only finitely many places
to make the subspaces and bases compatible with the integral model.

\subsection{Degrees of algebraic subgroups}
\begin{lemma}\label{lem:generalposition}
Let $B'\subset B_{\overline\Q}$ be an abelian subvariety isogenous to $(A_0^\vee)^l$. On the $\tau$ multiplicity space $P_\tau$ let $R_\tau$ be its $ql$-dimensional image under a rational isogeny projector. For any subset $\mathcal I$ of the $qm$ eigenlines in $P_\tau$ one has
\[
 \dim\!\left(R_\tau\cap \Span_L\{f_h:h\in\mathcal I\}\right)
       \le \frac{l}{m}|\mathcal I|.
\]
\end{lemma}
\begin{proof}
A splitting in the isogeny category gives an idempotent $p\in C_0$ for the induced subspace on the covariant universal-extension realization of $B$. Its image in $\End(P_\tau)$ has rank $ql$, as seen by conjugating a standard factor projector by an isogeny. The Galois action on the split algebra $C_0\otimes_{F,\tau}L$ over $\tau(F)$ fixes this idempotent and sends the primitive eigenprojectors of the maximal subfield to their Galois conjugates. By Skolem--Noether, every such semilinear automorphism of the matrix algebra is induced by a projective semilinear transformation of $P_\tau$. Thus the intersection dimension on the left is the same for all translates of $\mathcal I$ by $\Gal(L/\tau(F))$. This group acts transitively on the embeddings of the maximal subfield extending $\tau$. After a complex embedding give $P_\tau$ a Hermitian structure making the indicated eigenlines orthogonal. For any two subspaces the trace of the product of their orthogonal projections is at least the dimension of their intersection. In the average over all translates of $\mathcal I$, the coordinate projection has mean $|\mathcal I|/(qm)$ times the identity. Taking its product with the projection to $R_\tau$ gives the asserted bound. The descent used here is descent of the rational endomorphism algebra and its idempotent. It requires no Galois invariance of the abelian variety over $\tau(F)$.
\end{proof}

\begin{proof}[Verification of the geometric estimates]
With $|\mathcal I|=1$ and $l<m$, Lemma~\ref{lem:generalposition}
shows that the eigenline $Lf_{h_0}$ lies in no $R_\tau$ of a proper
abelian subvariety for $\tau=h_0|_F$. The chosen tangent image of $z_1$
has the form $f_{h_0}\otimes v$ with $v\ne0$. If it belonged to
$\Lie B'$, applying a linear functional taking $v$ to $1$ on the
second factor would put $f_{h_0}$ in $R_\tau$. Abelian subvarieties of
$B_{\C}$ arise from geometric rational idempotents, which are
unchanged under extension between algebraically closed fields.
Thus the Zariski closure of the exponential of the line projects
onto all of $B_{\C}$. It is a connected subgroup, and anti-affinity
from Section~\ref{sec:extensions} makes it all of $G_{\C}$.
This proves \eqref{eq:anchor}.

For a proper connected subgroup $J\subset G_{\overline\Q}$ with image $B'$ as above define
\[
 h_{\tau j}=\dim(T_{\tau j}\cap R_\tau),\qquad
 h_T=\sum_{\tau,j}b_{\tau j}h_{\tau j},\qquad
 h_F=\sum_{\tau,j}a_{\tau j}h_{\tau j}.
\]
The image of $W$ in $\Lie B$ meets $\Lie B'$ in dimension $h_T$. Similarly the universal vector kernel for $B'$ maps into $\Fil^1H^1_{\dR}(A_0^m)$ with intersection with $F_*$ of dimension $h_F$. These formulas follow from the displayed tensor decompositions. For each $N_{\tau j}$ the two spaces are respectively the tangent quotient and the Hodge subspace, and the corresponding multiplicity subspaces intersect in $T_{\tau j}\cap R_\tau$. The rank inequality of Lemma~\ref{lem:generalposition} gives
\[
 h_T\le (l/m)d,\qquad
 h_T+h_F=u\sum_{\tau,j}h_{\tau j}\le (l/m)\dim H_*=gl .
\]
Write $w=\dim(J\cap\ker\pi)$. The pullback of $G$ to $B'$ is classified by the map from the universal vector kernel for $B'$ to the kernel for $G$, of rank $gl-h_F$, by functoriality of the universal extension. After quotienting by $J\cap\ker\pi$ the pullback splits, since $J/(J\cap\ker\pi)\cong B'$. Its classifying map must then be zero. Thus $w\ge gl-h_F\ge h_T$. We also have $c_J\ge d-h_T\ge d(1-l/m)$. Lemma~\ref{lem:degree} and $\deg_P B'\ge1$ give, uniformly,
\[
 \frac{\deg_{\cL_{D,E}}X}{\deg_{\cL_{D,E}}\overline J}
   \ll D^{d-w}E^{g(m-l)}
   \le (D E^{g m/d})^{c_J}=N^{c_J}.
\]
This verifies \eqref{eq:subhyp}.
\end{proof}

\subsection{The commutant and the comparison of tensors}
\begin{proof}[Proof of Theorem~\ref{thm:centralizer}]
Suppose $r>1$ for a simple factor. Equations \eqref{eq:balanced}
and \eqref{eq:anchor}--\eqref{eq:subhyp} give the hypotheses of
Proposition~\ref{prop:direction}. The set of places in
\eqref{eq:advantage} contradicts its upper bound. Thus $r=1$ for
each simple isogeny factor. Each irreducible Mumford--Tate constituent
of $H^1(A)$ therefore stays irreducible on $U$. Distinct irreducible
types stay distinct by \cite[Lemma~4.1.3]{Tang}, using a maximal
Frobenius torus for the whole variety. The two actions have identical
isotypic decompositions, so their commutants are equal. The
Mumford--Tate commutant is the geometric endomorphism algebra acting
by pullback, as in Section~\ref{sec:frobenius}.
\end{proof}

\begin{lemma}\label{lem:rational-span}
Let $T$ be a rational space of Hodge tensors in a comparison
realization, and suppose that a rational basis of $T$ consists of
absolute Tate tensors under comparison. Any absolute Tate tensor
in the complex span of $T$ belongs to $T$.
\end{lemma}
\begin{proof}
In the de Rham realization the coordinates of both the tensor and
the basis are algebraic. A nonzero minor of the matrix of basis
vectors then shows that the coefficients of the tensor in this basis
are algebraic. Work over a common normal number field of definition.
At almost all places invariance of the tensor and each basis vector
under the absolute Frobenius implies invariance of those coefficients
under the local field Frobenius. For each conjugacy class in the
Galois group there are infinitely many places with representative
Frobenii in that class, by Chebotarev. Since all places above a
rational prime must satisfy the equality outside the finite
exceptional set, every element of the Galois group fixes the
coefficients. They are rational.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The commutants are equal by Theorem~\ref{thm:centralizer}. The
Mumford--Tate hypothesis gives equal ranks by \cite[Lemma~3.2.2]{Tang}.
Zarhin's lemma for nested connected reductive groups
\cite[\S5]{Zarhin}\cite[Lemma~3.2.3]{Tang} gives
$U_{\C}=G_{\MT}(A)_{\C}$ under comparison. The full absolute Tate
group lies between these groups and hence is equal to both.
In every tensor construction its invariant space is consequently
the complex span of the rational Hodge tensors. Since rational
Hodge tensors are absolute Tate, Lemma~\ref{lem:rational-span}
identifies the rational spaces. For powers of $A$ the weight-one
groups act diagonally, and the higher cohomology is obtained by
exterior powers.
\end{proof}

\section{Abelian motives and the Kuga--Satake construction}
\label{sec:motivic}

\subsection{Motivated correspondences in crystalline realization}
Write $h^i(X)$ for the degree-$i$ Andr\'e motive of a smooth projective variety, with rational coefficients.

\begin{lemma}\label{lem:motivated}
Let $B$ be an abelian variety satisfying the Mumford--Tate conjecture. Suppose that, after a finite extension, a motive $M$ is a direct summand of a finite sum of mixed tensor constructions on $h^1(B)$ and Tate objects, with motivated inclusion and retraction. Then the absolute Tate tensors in $M$ coincide with the rational Hodge tensors under comparison. This applies to all direct summands, finite direct sums, duals and tensor powers in the same category.
\end{lemma}

\begin{proof}
A motivated correspondence has compatible rational Betti and de Rham realizations, and its de Rham realization commutes with absolute crystalline Frobenius at almost all places after a field of definition for its data has been chosen. Indeed one can express a motivated cycle as a sum of pushforwards of products $\alpha\smile *\beta$ on auxiliary smooth projective varieties, with $\alpha,\beta$ algebraic and $*$ the Lefschetz involution \cite[\S2]{AndreMot}. Spread out the varieties, cycles, ample line bundles and morphisms away from finitely many places. Cycle classes, products and pushforwards commute with crystalline Frobenius with the indicated Tate twists. The Lefschetz involution uses the primitive decomposition and the inverses of the hard Lefschetz isomorphisms. These commute with Frobenius after the corresponding twists, because cupping with the twisted class of the polarization does. This verifies the assertion for every summand of the correspondence.

A motivated correspondence over $\C$ between fixed varieties over $\overline K$ is already defined over $\overline K$. Spread the auxiliary data over a smooth connected finite-type base over $\overline K$. The expression for the class in the fixed target cohomology is locally constant: relative cycle classes, cup products, the relative primitive decompositions, and proper pushforwards are maps of Betti local systems. Its value at a closed point of the base is the same class and uses data over $\overline K$. A finite set of inclusions and retractions then descends to one number field.

Let $i$ and $q$ denote the inclusion and its retraction. For an absolute Tate element $x$ of $M$ the tensor $i(x)$ is absolute Tate and hence a rational Hodge element by Theorem~\ref{thm:main}. Its image under $q$ is the required rational Hodge realization of $x$. In the other direction both maps are compatible with Hodge structures and crystalline Frobenius, so applying $q$ to the absolute Tate realization of $i(x)$ gives the claimed fixed de Rham class. Direct sums of mixed tensor constructions can be treated componentwise. The same argument applies to their tensor powers and duals.
\end{proof}

\subsection{The adjoint and abelian quotients}
\begin{theorem}\label{thm:motives}
Let $M$ be an Andr\'e motive over a number field, belonging geometrically to the tensor category generated by abelian varieties. If the Mumford--Tate conjecture holds for $M$, its absolute Tate tensors coincide with its rational Hodge tensors.
\end{theorem}

\begin{proof}
Over $\overline K$ the rational Betti realization identifies the tensor category $\langle M\rangle$ with the representations of the connected reductive group $H=\operatorname{MT}(M)$, by Andr\'e's theorem on abelian motives \cite[Th\'eor\`eme~0.6.2]{AndreMot}. Put $F=Z(H)\cap H^{\rm der}$, a finite group scheme. The natural morphism
\[
          H\longrightarrow H^{\rm ad}\times H^{\rm ab}
\]
is surjective with kernel $F$. The pullbacks of representations of its target are generated by the adjoint representation of $H^{\rm ad}$ on its Lie algebra and by one faithful rational representation of $H^{\rm ab}$. Write $N_1,\ldots,N_t$ for the simple $\Q$-summands of this adjoint object, and $N_0$ for the object realizing the faithful representation of $H^{\rm ab}$. All these are motivated tensor constructions after a finite extension, by the field-of-definition argument above. The Mumford--Tate conjecture descends to each $N_i$. The CM motive $N_0$ belongs after a finite extension to the category generated by a CM abelian variety, by \cite[\S4.16, Lemma~4.17]{Commelin}.

For each $i>0$, Deligne's construction, as recalled in \cite[\S8]{Commelin}, gives a complex abelian variety $B$ for which $N_{i,\C}$ is the hyperadjoint motive of $h^1(B)$. In particular the induced map $H_B=\operatorname{MT}(h^1(B))\to\operatorname{MT}(N_i)$ is its adjoint quotient. We record why a suitable weight-one realization exists over a number field. Choose a finite list of rational Hodge tensors, in mixed tensor constructions on $H^1(B)$, whose joint pointwise stabilizer is $H_B$. These tensors are motivated, as are an inclusion of $N_{i,\C}$ in a sum of tensors on $h^1(B)$ and a retraction. Spread the polarized abelian variety, all these motivated expressions and the splittings over a smooth connected base of finite type over $\overline K$, keeping $N_i$ constant. The tensors are horizontal for the Betti local systems by the cycle and Lefschetz description in Lemma~\ref{lem:motivated}. After specializing at a closed point $s$ and identifying the Betti fibers by parallel transport along a path, $H_s=\operatorname{MT}(h^1(B_s))$ is a subgroup of $H_B$. The map from $H_s$ to $\operatorname{MT}(N_i)$ remains surjective since $N_i$ is a tensor object of $h^1(B_s)$; under parallel transport it is the restriction of the original adjoint quotient. Its kernel is central in $H_s$ and its target is adjoint, so the kernel equals $Z(H_s)$.

All specialized motivic data descend to a number field. On this field the connected $\ell$-adic monodromy of $B_s$ surjects onto that of $N_i$, which equals $\operatorname{MT}(N_i)_{\Q_\ell}$. Its connected center equals $Z(H_s)^\circ_{\Q_\ell}$ by \cite[Lemma~4.18]{Commelin}. Its dimension is therefore at least $\dim Z(H_s)+\dim\operatorname{MT}(N_i)=\dim H_s$. The usual inclusion gives the Mumford--Tate conjecture for $B_s$. By \cite[Theorem~10.5]{Commelin}, the product of the abelian varieties just obtained, including the CM factor, satisfies the conjecture. Lemma~\ref{lem:motivated} proves the desired equality for every object of $\langle N_0,\ldots,N_t\rangle$. This is precisely the subcategory on which $F$ acts trivially.

Let $V$ be any mixed tensor construction on $M$, and $x$ an absolute Tate element of $V$. For $1\le j\le |F|$, the averaging projector onto $(\operatorname{Sym}^j V)^F$ is rational and $H$-equivariant, hence motivated. Its value at $x^{\otimes j}$ is absolute Tate, so is a rational Hodge element by the preceding paragraph. Consequently every $g\in H(\C)$ fixes the symmetric tensors
\[
                 \sum_{f\in F(\C)}(fx)^{\otimes j},
                 \qquad 1\le j\le |F|.
\]
Here we use Betti comparison. Applying any linear functional to each factor gives equality of the first $|F|$ power sums for the multisets of its values on $\{fx:f\in F(\C)\}$ and on $\{fgx:f\in F(\C)\}$. Newton's identities, with the linear functional regarded as an indeterminate, give equality of the products of the corresponding monic linear factors. Unique factorization gives equality of the two multisets of vectors. Thus the $H(\C)$-orbit of $x$ is finite. Since $H$ is connected, $x$ is fixed by $H$.

Every rational Hodge tensor in $V_{\mathrm B}^H$ is motivated, hence
absolute Tate by the compatibility proved in
Lemma~\ref{lem:motivated}. Lemma~\ref{lem:rational-span} now gives the
rational comparison.
\end{proof}

\subsection{Hyper-K\"ahler varieties and cubic fourfolds}
\begin{theorem}\label{thm:k3}
Let $X_1,\ldots,X_n$ be varieties over a number field, each a K3 surface, a projective hyper-K\"ahler variety of $K3^{[m]}$, generalized Kummer, $\mathrm{OG}6$ or $\mathrm{OG}10$ deformation type, or a smooth cubic fourfold. In the full cohomology of their product and of every power of that product, absolute Tate tensors coincide with rational Hodge tensors. The same holds for every motivated direct summand of mixed tensor constructions on these cohomologies.
\end{theorem}

\begin{proof}
For a K3 surface and for projective hyper-K\"ahler varieties of
$K3^{[m]}$, generalized Kummer, $\mathrm{OG}6$ and $\mathrm{OG}10$
types, the full Andr\'e motive is of abelian type by
\cite[Corollary~1.17]{FFZ}. In generalized Kummer type this includes
odd cohomology, by the qualification for the known deformation
types in \cite[\S2]{FFZErr}. The motivated Mumford--Tate theorem
\cite[Theorems~1.18 and~7.9]{FFZ} applies to products of these
varieties, extending the degree-two result obtained by Andr\'e
via Kuga--Satake \cite{AndreHK}. In particular the entire graded
cohomology of the product satisfies the Mumford--Tate conjecture.

For a smooth cubic fourfold $Y$, let $F(Y)$ be its variety of
lines. The incidence correspondence identifies
$H^4_{\mathrm{prim}}(Y)(1)$ with $H^2_{\mathrm{prim}}(F(Y))$, and
$F(Y)$ is of $K3^{[2]}$ type by Beauville and Donagi \cite{BD}.
The remaining cohomology of $Y$ is Tate. The incidence map and
the primitive projectors give the corresponding inclusion in
Andr\'e motives \cite[Remark~7.8]{FFZ}. Thus a product with cubic
fourfold factors is motivated by the product in which each such
factor is replaced by $F(Y)$. The K\"unneth isomorphism and
\cite[Theorem~7.9]{FFZ} give abelian type and the Mumford--Tate
conjecture for the motive of the product with all factors included.
Apply Theorem~\ref{thm:motives}. Powers and motivated tensor
summands stay in that Tannakian category, and their monodromy
and Mumford--Tate groups are the corresponding quotient groups.
\end{proof}

\section{Mixed realizations of one-motives}
\label{sec:mixed}
A Deligne one-motive up to isogeny has the form $M=[Y\to G]$, where
$Y$ is a lattice and $G$ is an extension of an abelian variety $A$ by a torus
$T$. We work over $\alg$ with a fixed embedding into $\C$.
In the homological convention the three graded pieces are
$Y_\Q$, $H_1(A)$ and $X_*(T)_\Q(1)$, of weights $0,-1,-2$.
We compare groups on the same fibre functor after extension to
$\C$, using the comparison isomorphism for the Betti and de Rham forms.

Here the absolute filtered Ogus realization $R_\Og$ is taken in the
filtered direct limit of the categories $\mathbf{FOg}(K)$ over finite
extensions $K/\Q$ in $\alg$, with their base-change functors. All objects,
maps, and finite diagrams used in the proof descend to one of these fields.
A morphism from the unit is a de Rham vector defined over a number field
and fixed by the semilinear absolute crystalline Frobenius at all but
finitely many places over some field of definition. The category is
$\Q$-linear, abelian, rigid, and has a faithful exact fibre functor valued
in $\alg$-vector spaces. For example its endomorphisms of the unit are
$\Q$: an algebraic number fixed by local Frobenius at almost every place is
fixed by all elements of the Galois group of a normal field of definition,
by Chebotarev. Weight filtrations are strict, since Frobenius eigenvalues
in different weights have different complex absolute values. The
conventions for the covariant realization of one-motives are those of
\cite{ABB,CLM}. They account for the duals and Tate twists in passing
from cohomology to homology.

The rational de Rham--Betti realization $R_\dRB$ has as objects triples
$(V_B,V_{\mathrm{dR}},\iota)$ of a rational Betti space, an $\alg$-linear
de Rham space and a complex comparison isomorphism. Morphisms respect the
two structures. For $R=R_\Og$ or $R_\dRB$ write $G_R(M)$ for the
automorphism group of the fibre functor on the full Tannakian category
generated by $R(M)$, including subquotients. There is a closed immersion
\[
                  G_R(M)\ \lhook\joinrel\longrightarrow\ G_\mot(M).
\]
Indeed the realizations factor through rational Nori motives, and the
action on the common underlying finite-dimensional representation is
faithful. For $R_\Og$, use relative cohomology of good pairs in
\cite[Theorem~4.5]{CLM}. For two good pairs, the exterior product
is the K\"unneth isomorphism to the cohomology of the product pair
in the summed degree. It is compatible with the de Rham and the
crystalline realizations and their weights, so the Nori realization
is a tensor functor and extends by the invertible Tate object.
The comparison with the one-motivic realization is
\cite[Proposition~5.1]{CLM}. For $R_\dRB$, use the two standard
realizations with their comparison. Over $\alg$, Andr\'e's theorem
\cite{Andre} identifies the Nori group of $M$ with $\MT(M)$ under Betti
realization.

\begin{theorem}\label{thm:mixed}
For every one-motive $M$ the comparison identifies
\begin{align*}
      R_uG_R(M)&=R_u\MT(M),\\
      G_R(M)=\MT(M)&\quad\Longleftrightarrow\quad
      G_R(\gr M)=\MT(\gr M).
\end{align*}
These are equalities of algebraic groups under the above closed immersion.
For de Rham--Betti realization the result also holds with Betti
coefficients in any subfield of $\alg$, as made precise in
Theorem~\ref{thm:mixed-all-coefficients}.
\end{theorem}

Jossen proved the comparison on unipotent radicals for the $\ell$-adic
realization \cite{Jossen}. We use the associated semiabelian variety and
the extension described in Deligne's appendix to that article.
Andr\'e's theorem gives the Nori--Hodge comparison \cite{Andre}.
Results on blended extensions give a related approach to its
unipotent part \cite{Esk}.

\section{Subobjects of semiabelian realizations}
We use three facts about $R$. The realization of one-motives up to
isogeny is exact and fully faithful. For $R_\Og$ this is
\cite[Theorem~3.14]{ABB}, with base change and passage to the above
filtered limit. For $R_\dRB$ it is \cite[Theorem~2.7.1]{ABBK} after
rationalization. Second, $R(H_1(B))$ is semisimple in the ambient
realization category for each abelian variety $B$. For the ordinary
de Rham--Betti realization this follows from the analytic subgroup
theorem, see \cite{KSV}. For the Ogus realization use the semisimplicity
of $H^1$ in Andr\'e's treatment of realizations of abelian varieties,
as in \cite[Lemma~6.1 and \S6.4]{Kahn}. Here is an argument in the
absolute filtered category. By Poincar\'e reducibility over $\alg$ it
suffices to treat a geometrically simple abelian variety $B$. A
subobject gives a de Rham
subspace $W$ over a finite number field $L$ which is preserved by
semilinear crystalline Frobenius outside finitely many places. Its
polarization orthogonal has the same property. Enlarge $L$ so that a
polarization and a good integral model away from finitely many places
are defined. Under $H^1_{\mathrm{dR}}(B)=\operatorname{Lie} E(B^\vee)$
the reduction of crystalline Frobenius agrees with the restricted
$p$-power map on invariant derivations \cite[p.~138]{Mumford}.
Bost's algebraicity theorem \cite[Theorem~2.3]{Bost} makes
each of $W,W^\perp$ a Lie algebra of a connected algebraic subgroup of
the universal vector extension. A subgroup that dominates $B^\vee$ is
the whole extension: pushing out by its intersection with the vector
kernel would otherwise split a nontrivial vector quotient up to
isogeny, contrary to universality. Thus any proper one is contained
in the vector kernel, whose Lie algebra is the Lagrangian
$F^1 H^1_{\mathrm{dR}}(B)$. If $0\ne W\ne H^1$, applying this to both
orthogonals gives $W=F^1H^1_{\mathrm{dR}}(B)$.

We record why this last possibility cannot occur. Outside a finite set
choose a rational prime completely split in a normal field of
definition, and a place over it. Preservation of the Hodge subspace
by crystalline Frobenius at this unramified degree-one place implies
ordinary canonical lifting, and hence complex multiplication
\cite[proof of Theorem~2.3.5]{Tang}. At any of the other good unramified
places outside the exceptional set, preservation of this same filtration
forces ordinary reduction. Mazur's divisibility
\cite[Theorem~7.6]{Mazur} on the integral Hodge subspace gives slopes
at least one there, by applying the divisibility at every iterate of
absolute Frobenius and then dividing relative slopes by the residue
degree. All slopes on $H^1$ lie between zero and one, and their sum
is $\dim B$.
This contradicts the existence of supersingular reductions for a
CM abelian variety. Indeed choose infinitely many rational primes with
Frobenius complex conjugation on the Galois closure of a CM field
acting with rank one on $H^1$. Each local orbit of embeddings then
consists of a conjugate pair, exactly one of which lies in the CM
type. The Shimura--Taniyama formula gives slope $1/2$ in every
component \cite{CMred}. Ordinary and supersingular Newton polygons
are preserved by finite extension of the residue field. This proves
simplicity in the absolute realization category. Third, the category generated
by the graded pieces is semisimple: tensor products and duals of
semisimple objects in a characteristic-zero Tannakian category remain
semisimple \cite[Proposition~2.1]{Kahn}.

\begin{lemma}\label{le:sub}
Let $B$ be semiabelian over $\alg$. Every subobject of $R([0\to B])$ is
the realization of a semiabelian subvariety up to isogeny, as a subobject
with its given inclusion.
\end{lemma}
\begin{proof}
For a torus, after splitting it the realization is a sum of copies of
the simple Tate object. Its subobjects are images of rational idempotents,
so come from subtori up to isogeny. For an abelian variety, semisimplicity
gives an idempotent, and full faithfulness realizes it by an element of
$\End^0(B)$. Now write $0\to T\to B\to A\to0$. For a subobject
$S\subset R(B)$ let $R(T')=S\cap R(T)$ and let $R(A')$ be its image
in $R(A)$. Exactness makes $S/R(T')$ a splitting of the realized
extension
\[
 0\to R(T/T')\to R(B|_{A'}/T')\longrightarrow R(A')\to0,
\]
where $B|_{A'}$ is the preimage of $A'$. Full faithfulness on
one-motives realizes that splitting by a homomorphism up to isogeny.
Taking the preimage of its image under $B|_{A'}\to B|_{A'}/T'$ gives
the required semiabelian subobject. This construction also covers
vanishing abelian or toric parts.
\end{proof}

\section{The essential extension}
Write $D_M=W_{-1}\underline{\End}(M)$ in the Nori category.
Deligne's construction, as described in \cite[\S3, Appendix~A]{Jossen},
supplies a semiabelian variety $U(M)$ and a point $u\in U(M)(\alg)$ up
to isogeny. The object $D_M$ is $[0\to U(M)]$. The extension
\[
 0\longrightarrow D_M\longrightarrow
          [\mathbb Z\xrightarrow{u} U(M)]\longrightarrow\one
                 \longrightarrow0                         \label{eq:canonical}
\]
represents the class $\operatorname{cl}(M)$ in
$\Ext^1(\one,D_M)$. Equivalently, for each $p$ take the class of the
extension of $M/W_pM$ by $W_pM$, identify it with a class of the unit by
$\underline{\Hom}(M/W_pM,W_pM)$, and sum the pushouts of these classes
to $D_M$. This latter definition proves compatibility with both
realization functors. To see the first description at the Nori level,
one can first use Jossen's computation in mixed Hodge structures and
then use Andr\'e's equality of Tannakian groups on the category generated
by the finite direct sum of the one-motives in question. The
isomorphisms, the inclusions in the endomorphism object and the pushout
diagrams are therefore all Nori-motivic.

Let $P(M)\subset U(M)$ be the smallest semiabelian subvariety which
contains a nonzero multiple of $u$. Equivalently it is the identity
component of the Zariski closure of $\mathbb Z u$. The extension
\eqref{eq:canonical} modulo a semiabelian $P\subset U(M)$ splits up to
isogeny precisely when $u$ is torsion in $(U(M)/P)(\alg)$. In fact a
section in the category of one-motives is a lift of a nonzero integral
multiple of the identity on the lattice, whose image must be sent to
zero by the differential. Consequently $P(M)$ is exactly the least such
semiabelian $P$.

For completeness recall the Tannakian characterization of this
subobject. In a characteristic-zero category with an exact tensor weight
filtration, suppose that the corresponding weight homotheties belong to
the group of $\gr M$. Let $G=G(M)$ and $H=G(\gr M)$. The map $G\to H$
is faithfully flat. Its kernel $N$ is unipotent, since it acts trivially on
each graded piece. Put $\mathfrak n=\Lie(N)\subset
W_{-1}\underline{\End}(M)$, as an object for the adjoint action of $G$.
Deligne's essential-extension lemma \cite[Proposition~A.3]{Jossen}
identifies $\mathfrak n$ with the least subobject $V$ for which
$\operatorname{cl}(M)$ comes from $\Ext^1(\one,V)$. Equivalently,
$\operatorname{cl}(M)$ becomes zero on quotienting by $V$. Here the
quotient criterion follows from the long exact sequence for the
extension class, or directly by pulling back along a splitting.
In Deligne's proof one pulls the tangent algebra back along the
weight homomorphism $\Lie(\wt)\to\Lie(H)$. The resulting extension
of $\one$ by $\mathfrak n$ pushes out to $\operatorname{cl}(M)$.
Its essentiality follows by taking brackets with each negative weight
piece: the infinitesimal weight homothety acts there by its nonzero
weight. The characterization descends under change of fibre functor.

For $R_\Og$ the category generated by the graded pieces has a
functorial splitting by weight. Indeed, for a subobject of a direct
sum of pure objects, choose a good place where the subspace is
preserved by the relative Frobenius. Eigenvalues of distinct weights
have distinct complex absolute values. The projections onto the
weight summands are polynomials in this local Frobenius. Thus they
preserve the subspace locally and hence over its field of definition.
The resulting global projectors are morphisms in $R_\Og$, and the
splitting passes to quotients. The corresponding weight homomorphism
gives the application of Deligne's argument in the filtered Ogus
category. For de Rham--Betti realization,
Section~\ref{sec:algcoeff} uses the three weights of the one-motive
directly.

\begin{proof}[Proof of Theorem~\ref{thm:mixed} for the Ogus realization]
Apply the characterization first in the Nori category, where the
identification with $P(M)$ also follows from \cite[Theorem~5.2]{Jossen}
and \cite{Andre}. In the realization category, Lemma~\ref{le:sub}
says that each subobject of $R(D_M)$ is $R(P)$ for some semiabelian
$P\subset U(M)$. The quotient of $R(\operatorname{cl}(M))$ by $R(P)$
is the realization of the one-motive extension
$[\mathbb Z\to U(M)/P]$. Full faithfulness on one-motives detects its
splitting. It therefore splits exactly for $P$ containing $P(M)$ up to
isogeny. Minimality now gives $\Lie N=R(P(M))$ in $R(D_M)$, with the
same inclusion as on the motivic side. Since the graded groups are
reductive, their kernels are the unipotent radicals. In characteristic
zero unipotent groups are connected and are determined by their Lie
algebras as subgroups of the group of strictly filtration-unipotent
matrices. This proves the first assertion, including the group structure.
Both group maps onto their graded groups are faithfully flat. Inside
$\MT(M)$ a closed subgroup with the same kernel is the whole inverse
image of its image in $\MT(\gr M)$. This proves the second assertion.
\end{proof}

\section{Algebraic Betti coefficients and three successive weights}
\label{sec:algcoeff}

Fix a subfield $L\subseteq\overline{\mathbb Q}\subset\mathbb C$,
possibly of infinite degree over $\mathbb Q$. Let $R_L$ denote the
de Rham--Betti realization with de Rham space over $\overline{\mathbb Q}$
and Betti space over $L$, as in \cite{KSV}, and let $G_L(M)$
be its Tannakian group for the neutral Betti fibre functor. The
motivic comparison group is $\operatorname{MT}(M)_L$. Extending
the Betti coefficient field in the realization category can introduce
additional subobjects; one cannot deduce its Tannakian group merely
by scalar extension of the rational realization group.

\begin{lemma}\label{lem:coeff-sub}
The functor $R_L$ on Deligne one-motives with $L$-coefficients is
fully faithful, and its essential image is closed under subobjects
and quotients of one-motivic realizations.
\end{lemma}
\begin{proof}
We give the subobject argument, retaining nonsplit extensions.
Write $H_B,H_{\rm dR}$ for the covariant realizations and
$\langle\omega,\gamma\rangle$ for the period pairing with a de Rham
linear functional. For an ordinary one-motive $N$ and a rational
Betti vector $v$, the analytic subgroup theorem for one-motives
\cite[Theorem~9.7]{mixed-HW} provides a sub-one-motive $N_v\subset N$
containing $v$ on Betti realizations and satisfying
\[
 \{\omega\in H_{\rm dR}(N)^\vee:\langle\omega,v\rangle=0\}
       = H_{\rm dR}(N_v)^\perp .
\]
This is the homological form of the exact sequence used in
\cite[proof of Proposition~5.1]{KSV}. Their Remark~5.9 explicitly
observes that the coefficient argument extends to this mixed theorem.

For $v=\sum_{i=1}^a\lambda_i v_i$ in $H_B(N)\otimes L$, with
$\lambda_i\in L$ and $v_i$ rational, apply that theorem to
$\mathbf v=(v_1,\ldots,v_a)$ in $N^a$. Take the image $U_v$ of the
resulting subobject under the $L$-linear morphism
$(x_i)\mapsto\sum\lambda_i x_i$ of coefficient one-motives.
Then $v\in H_B(U_v)$ and
\[
 \operatorname{Ann}(v)=H_{\rm dR}(U_v)^\perp.
\]
Indeed a functional on $N$ annihilates $v$ precisely when its
pullback to $N^a$ annihilates $\mathbf v$.
Every coefficient one-motive is a summand of a scalar extension of
a rational one-motive. For finite $L/\mathbb Q$, restrict coefficients
and use the diagonal direct factor of $L\otimes_{\mathbb Q}L$,
which exists by separability. In general all finite presentations and
idempotents involved descend to a finite coefficient subfield.
Thus the same assertion for a vector of any coefficient one-motive
follows by applying the construction in an ambient rational
one-motive and projecting back to the summand.

If $S\subset R_L(N)$ is a subobject, choose an $L$-basis $v_j$ of its
Betti part. The equality of annihilators shows that
$H_{\rm dR}(U_{v_j})\subseteq S_{\rm dR}$, because every functional
vanishing on $S_{\rm dR}$ annihilates the period of $v_j$.
The comparison isomorphism then gives $R_L(U_{v_j})\subseteq S$.
Their sum equals $S$ by its Betti basis. Quotients follow by exactness.
The graph of a morphism of realizations is now the image of a
sub-one-motive of the direct sum. Its projection to the source is an
isomorphism, since this holds on Betti realizations. This proves
full faithfulness.
\end{proof}

\begin{lemma}\label{lem:three-weights}
Let $H$ be a linear algebraic group over a field $L$ of characteristic
zero, acting faithfully on a vector space $V$ with an invariant
filtration in weights $-2,-1,0$. Assume that the image on the
associated graded is reductive. Set
$D=W_{-1}\operatorname{End}(V)$ and $U=R_u H$.
Let $E$ be the pullback of the extension
\[
 0\longrightarrow D\longrightarrow W_0\operatorname{End}(V)
       \longrightarrow\bigoplus_i\operatorname{End}(\operatorname{gr}_iV)
       \longrightarrow0
\]
along $1\mapsto\sum_i i\operatorname{id}_{\operatorname{gr}_iV}$.
There exists an $H$-submodule $D'\subset D$ of dimension
$\dim U$ such that $E/D'$ splits.
\end{lemma}
\begin{proof}
The kernel of the action on the graded is unipotent and equals $U$.
Choose over $L$ a Levi subgroup $C\subset H$ and a $C$-equivariant
splitting of the filtration. Let $s$ be the resulting grading operator
and $d(x)=[x,s]$. On endomorphisms of degree $-j$, $d$ acts by $j$,
so it is invertible on $D$. Put
$D'=d(\operatorname{Lie}U)$. The Levi subgroup preserves $D'$.
Writing $x=x_{-1}+x_{-2}$ and $y=y_{-1}+y_{-2}$ for elements of
$\operatorname{Lie}U$, one has
\[
 [x,d(y)]=[x_{-1},y_{-1}]=[x,y]=\tfrac12 d([x,y])\in D'.
\]
Here terms of degree at most $-3$ vanish. It follows in characteristic
zero that $D'$ is also $U$-stable. Moreover $[x,d(x)]=0$, so
$\operatorname{Ad}(\exp x)s-s=d(x)\in D'$. The class of $s$ modulo
$D'$ is fixed by $C$ and $U$ and supplies a section of $E/D'$.
\end{proof}

\begin{theorem}\label{thm:mixed-all-coefficients}
For every Deligne one-motive $M$ over $\overline{\mathbb Q}$ and every
subfield $L\subseteq\overline{\mathbb Q}$, the inclusion
$G_L(M)\subseteq\operatorname{MT}(M)_L$ identifies their unipotent
radicals. Furthermore $G_L(M)=\operatorname{MT}(M)_L$ if and only if
$G_L(\operatorname{gr}^W M)=\operatorname{MT}(\operatorname{gr}^W M)_L$.
The statement includes $L=\mathbb Q$.
\end{theorem}
\begin{proof}
In the representation category of $\operatorname{MT}(M)_L$, the minimal
subobject of $D_M=W_{-1}\underline{\operatorname{End}}(M_L)$ on
quotienting by which $\operatorname{cl}(M_L)$ splits is
$\mathfrak u_{\rm mot}=\operatorname{Lie}R_u\operatorname{MT}(M)_L$.
This follows from Deligne's argument \cite[Appendix~A,
Proposition~A.3]{Jossen}, applied after scalar extension. Both
$D_M$ and the canonical extension of the unit by $D_M$ are realized
by one-motives, as above. Lemma~\ref{lem:coeff-sub} shows that any
subobject $S\subset R_L(D_M)$ comes from a coefficient sub-one-motive,
with its prescribed inclusion. The quotient extension remains
one-motivic, and its splitting is detected by full faithfulness.
Thus every $S$ supporting the realized extension contains
$R_L(\mathfrak u_{\rm mot})$. This conclusion uses the motivic
weight cocharacter, which exists for the Mumford--Tate group.

The image of $G_L(M)$ on the graded pieces is reductive by the
semisimplicity on abelian and Tate pieces
\cite[Theorems~5.10 and~5.12]{KSV}. The proof of Deligne's
Proposition~A.3 identifies $\operatorname{cl}(M_L)$ with the extension
in Lemma~\ref{lem:three-weights}, up to the harmless overall sign
from the choice of grading operator. This last description is the
pullback of an extension of filtered endomorphisms and commutes with
realization regardless of whether the realized graded group contains
a weight cocharacter. Lemma~\ref{lem:three-weights} therefore gives
\[
 \dim\mathfrak u_{\rm mot}\le\dim R_uG_L(M).
\]
The realized radical acts trivially on the graded pieces. It is
therefore a subgroup of the motivic radical. The dimension bound
and connectedness give equality. Surjectivity of both groups onto
their graded images gives the last assertion.
\end{proof}

In particular, let the abelian part be isogenous to a product of
elliptic curves. If $L$ contains at most one of the imaginary
quadratic fields of the CM isogeny classes occurring in that product,
then the full comparison holds for $M$, by
\cite[Theorem~5.13(ii)]{KSV}. At $L=\overline{\mathbb Q}$
this includes arbitrary powers of non-CM elliptic curves together
with powers of one CM elliptic curve. It also holds, for
$L=\overline{\mathbb Q}$, if the abelian part is a geometrically
simple non-CM abelian surface with geometric endomorphism algebra
different from $\mathbb Q$, by \cite[Theorem~5.16(ii)]{KSV}.
Arbitrary toric extensions and marked algebraic points are permitted
in these conclusions.

\section{Consequences for one-motives}
\label{sec:mixed-coro}
If the abelian part $A$ of $M$ is nonzero, $\one$ and $\Q(1)$ belong
to the category generated by $H_1(A)$, by the polarization.
Consequently the comparison for $\gr M$ is precisely that for $A$.
If $A=0$, the graded pieces are sums of unit and Tate objects.
The Tate character has infinite order, by the eigenvalues of relative
Frobenius in the Ogus setting and the transcendence of $2\pi i$ in
the de Rham--Betti setting. This applies also with algebraic Betti
coefficients.

\begin{corollary}\label{cor:ogus-onemotives}
Let $M$ be a Deligne one-motive over $\overline{\Q}$ whose abelian
part satisfies the Mumford--Tate conjecture over a number field of
definition. Then the filtered Ogus group equals the Mumford--Tate
group. In particular the conclusion holds when the abelian part
is an abelian surface or a geometrically simple abelian variety
of prime dimension.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:main} and~\ref{thm:mixed} and the comparison for
the graded pieces. The connected monodromy groups of products of
elliptic curves satisfy the Mumford--Tate conjecture
\cite[Theorem~1 and \S6.2]{Kahn}, which also gives the geometrically
nonsimple surface case. The isogenies and endomorphisms in these
arguments can be defined after a finite base extension.
\end{proof}

\begin{corollary}
For any one-motive whose abelian part is isogenous to a product of elliptic
curves, all rational Hodge tensors in its tensor constructions agree with
its absolute Frobenius tensors, and also with its rational de Rham--Betti
tensors under comparison. The torus, lattice, extension class and points
in the one-motive are arbitrary.
\end{corollary}
\begin{proof}
Kahn's Theorem~1 and Sections~6.3--6.4 in \cite{Kahn} identify the
realization groups of products of elliptic curves with their Lefschetz
group after allowing a finite extension of the field of definition.
The latter is their Mumford--Tate group. Apply Theorem~\ref{thm:mixed}
and, for the de Rham--Betti comparison, use
Theorem~\ref{thm:mixed-all-coefficients} with $L=\Q$.
Comparison of the invariant spaces descends from $\C$ to $\Q$ by
faithful flatness, giving equality of the rational tensor spaces.
\end{proof}

In particular the corollary applies to the relative $H^1$ of a smooth
open curve with a reduced finite set of marked points, whenever the
Jacobian of its smooth compactification is isogenous to a product of
elliptic curves. This follows from the Picard one-motive and the
comparison of relative cohomology \cite[Proposition~5.1]{CLM}. It
also applies to every one-motive $[Y\to T]$ with $T$ a torus.

\section*{Use of artificial intelligence}
OpenAI language models assisted with exploring proof strategies,
developing and checking arguments, searching the literature and
editing the manuscript. The author takes responsibility for the
mathematical claims and the text.

\end{document}